%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Triangle Codes of Graphs: Exact Values on Seven and Eight Vertices, and the Dual Problem on n Vertices},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05D05, 05C35, 94B05, 68V20},
  pdfkeywords={graph codes, triangle codes, symmetric difference, triangle-free graphs, symmetrization, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\Kt}{K_3}
\newcommand{\Codd}{C_{\mathrm{odd}}}
\newcommand{\MK}{M_{K_3}}
\newcommand{\MC}{M_{\Codd}}
\newcommand{\DK}{D_{K_3}}
\newcommand{\DC}{D_{\Codd}}
\newcommand{\FF}{\mathbb{F}_2}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\orb}{\operatorname{orb}}
\newcommand{\lean}[1]{\path{#1}}
\newcommand{\codeword}[1]{\{\texttt{#1}\}}
\input{numbers.gen.tex}

\title[Triangle Codes of Graphs]{Triangle Codes of Graphs: Exact Values on Seven and Eight Vertices, and the Dual Problem on $n$ Vertices}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 7, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/alon-korner-triangle-free-code-capacity}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A family of graphs on $n$ labeled vertices is a triangle code if the symmetric difference of any two members contains a triangle. Alon et al. bounded its largest size $M_{K_3}(n)$, and the odd-cycle analogue $M_{C_{\mathrm{odd}}}(n)$, by $2^{\binom{n}{2}-\lfloor n^2/4\rfloor}$, attained for $n\le 6$ and $n\le 7$. We show $M_{K_3}(7)=512$ and $M_{K_3}(8)=M_{C_{\mathrm{odd}}}(8)=4096$, so equality holds for $3\le n\le 8$; $n\ge 9$ is open. If no difference may contain a triangle (or odd cycle), the maxima $D_{K_3}(n)$ and $D_{C_{\mathrm{odd}}}(n)$ equal $2^{\lfloor n^2/4\rfloor}$ for every $n\ge 0$; for large $n$ this also follows from Balogh's theorem. For $n\ne 3$ the largest linear such families are exactly the subgraph spaces of balanced complete bipartite graphs. Linear triangle codes attaining the bipartite bound have no transposition ($n\ge 5$), $3$-cycle ($n\ge 6$) or double transposition (odd $n\ge 7$) symmetry; at $n=8$, there exist two non-isomorphic such codes sharing order-$7$ symmetry. Main results: 5 of 5 in Lean (17 of 17 total). Companion page and archive: \url{https://mathdiscoveries.org/results/alon-korner-triangle-free-code-capacity}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Codes whose words are graphs were defined by Alon, Gujgiczer,
K\"orner, Milojevi\'c and Simonyi~\cite{alon2023}. Write $[n]$ for a set
of $n$ labeled points, $A\oplus B$ for the symmetric difference of graphs
on $[n]$, and $m(n)=\fl{n^2/4}$, the number of edges of the balanced
complete bipartite graph on $n$ vertices. For a class $\cF$ of graphs,
$M_{\cF}(n)$ is the largest size of a family of graphs on $[n]$ in which
$A\oplus B$ contains a member of $\cF$ for all distinct members $A,B$, and
$D_{\cF}(n)$ (the \emph{dual problem}) that of a family in which no such
$A\oplus B$ does. Here $\cF$ is $\Kt$ or the class $\Codd$ of odd cycles. A family admissible for $\MK$ is a \emph{triangle code}, and
it is \emph{linear} if it is a subspace of the $\FF$-space of graphs on
$[n]$ under $\oplus$.

Bipartite graphs have no odd cycle, which gives, for all $n$,
\begin{equation}\label{eq:upper}
  \begin{gathered}
    \MK(n)\le\MC(n)\le 2^{\binom n2-m(n)},\\
    \DK(n)\ge\DC(n)\ge 2^{m(n)}
  \end{gathered}
\end{equation}
(Proposition~\ref{prop:upper}, Section~\ref{ssec:dual}
and~\cite[Proposition~9]{alon2023}). $\MK$ attains the first bound for
$3\le n\le 6$, and $\MC$ also at $n=7$ \cite[Propositions~14--17]{alon2023}.
The authors could not prove it for $\MK(7)$ and asked whether it holds
always or for infinitely many $n$ (Problem~4 there). A linear triangle code
of dimension $\binom n2-m(n)$ is \emph{optimal}.

\begin{theorem}[Seven and eight vertices; Lean]\label{thm:values}
The values are
$\MK(7)=\MC(7)=512$ and $\MK(8)=\MC(8)=4096$. There is a linear
triangle code of dimension $9$ on $7$ vertices and one of dimension $12$
on $8$ vertices.
\end{theorem}
Of these values only $\MC(7)=\val{mc_7}$ is in~\cite{alon2023}. So equality
holds in the first bound of~\eqref{eq:upper} for $3\le n\le 8$; $n\ge 9$
remains open.

\begin{theorem}[The dual problem; Lean]\label{thm:dual}
The equations
$\DK(n)=\DC(n)=2^{m(n)}$ hold for every $n\ge 0$.
\end{theorem}

\begin{theorem}[Linear families in the dual problem; Lean]\label{thm:lindual}
Let $n\ge 0$ and let $S$ be a linear family of graphs on $[n]$ none of
whose members contains a triangle. Then $\dim S\le m(n)$. If $n\ne 3$,
then $\dim S=m(n)$ if and only if $S$ is the family of all subgraphs of
a balanced complete bipartite graph on $[n]$ (one with $m(n)$ edges).
\end{theorem}

\begin{theorem}[Symmetries that optimal codes do not have;
  Lean]\label{thm:symmetry}
Let $V$ be an optimal linear triangle code on $[n]$ (a linear triangle
code of dimension $\binom{n}{2}-m(n)$, attaining the bipartite upper bound).
\begin{enumerate}[label=(\roman*),nosep]
\item If $n\ge 5$, then $V$ is not invariant under any transposition of
  $[n]$.
\item If $n\ge 6$, then $V$ is not invariant under any $3$-cycle.
\item If $n\ge 7$ and $n$ is odd, then $V$ is not invariant under any
  product of two disjoint transpositions.
\end{enumerate}
\end{theorem}

\begin{theorem}[Two codes on eight vertices; Lean]\label{thm:twocodes}
There are a permutation $\pi$ of order $7$ of the $8$ vertices and two
optimal linear triangle codes $V$ and $W$ on $8$ vertices, both
invariant under $\pi$ and both containing the complete graph $K_8$, such
that $V$ has exactly $7$ members with $4$ edges and $W$ has none. No
permutation of the vertices maps $V$ to $W$.
\end{theorem}

For large $n$, Theorem~\ref{thm:dual} also follows from a theorem of
Balogh~\cite{balogh2006}, and Theorem~\ref{thm:lindual} is close to a
result of Beers and Botnan~\cite{beersbotnan2025}
(Section~\ref{sec:prior}).

\begin{remark}[What is not proved]\label{rem:scope}
For $n\ge 9$ we do not know $\MK(n)$, $\MC(n)$ or whether optimal codes
exist (Theorem~\ref{thm:symmetry} may hold vacuously there); for
$5\le n\le 8$ they exist (Theorem~\ref{thm:values},
Proposition~\ref{prop:small}). Nonlinear dual maximizers lie outside our
formalization, and $n=3$ is excluded in Theorem~\ref{thm:lindual}
(Section~\ref{ssec:lindual}).
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/discovery_architecture.png}
  \caption{Results, discovery route and proof tiers, with counts from the
    claim ledger (Section~\ref{sec:trust-boundary}) and the axiom receipt.}
  \label{fig:architecture}
\end{figure}

\paragraph{An illustration.}
The box checks the first code of Table~\ref{tab:bases}, with edges as
two-digit strings and graphs as bit masks. The \valword{dim7} basis graphs
span $2^{\val{dim7}}$ graphs under \texttt{xor}, and each of the
\val{nonzero7} nonzero ones is tested for a triangle.

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check: \val{mk3_7} graphs on 7 points\ }},
  labelposition=topline
]
from itertools import combinations as C
B = """01 04 14;02 05 06 26;03 06 12 13 14 24;03 05 13 14 15 16 23
25 26 34;03 05 06 13 15 26 35;05 13 16 36;04 06 14 15 16 23 45;04
05 06 13 14 15 23 24 25 46;03 13 15 24 25 26 56"""
bit = {a + b: 1 << i for i, (a, b) in enumerate(C("0123456", 2))}
tri = [bit[a+b] + bit[a+c] + bit[b+c] for a, b, c in C("0123456", 3)]
span = {0}
for g in B.split(";"):
    span.update({x ^ sum(bit[e] for e in g.split()) for x in span})
print(len(span), all(any(x & t == t for t in tri) for x in span - {0}))
\end{Verbatim}
\end{paperbox}

\noindent It prints \texttt{\val{mk3_7} True}, which
with~\eqref{eq:upper} gives $\MK(7)=\val{mk3_7}$.

\paragraph{Roadmap.}
First, Section~\ref{sec:setup} fixes definitions and Lean names; second,
Section~\ref{sec:proofs} gives the proofs; third,
Section~\ref{sec:computation} covers the computations.

\section{Definitions, Notation, and Setup}\label{sec:setup}

Graphs are simple, on $[n]$ (\texttt{Fin n} in Lean, with elements
$0,\dots,n-1$). Pairs of distinct vertices form \lean{UEdge}~$n$, and a
graph is a map from pairs to $\FF$ (\lean{Graph}~$n$); so addition is
symmetric difference, in a space of dimension $\binom n2$.

\paragraph{Triangles and odd cycles.}
$G$ has a triangle if some $a<b<c$ are pairwise adjacent
(\lean{HasTriangle}), and an odd cycle if some $2k+3$ distinct vertices,
$k\ge 0$, are adjacent in cyclic order (\lean{HasOddCycle}). It is
bipartite if some $2$-coloring has no edge inside a color class
(\lean{IsBipartite}).

\paragraph{Codes.}
A finite family $C$ is a triangle code (\lean{IsTriangleCode}) or an
odd-cycle code (\lean{IsOddCycleCode}) if $G\oplus H$ contains a triangle,
respectively an odd cycle, for all $G\ne H$ in $C$. The largest sizes are
\lean{M_K3} and \lean{M_Codd}, equal to $1$ for $n\le 2$. A linear
triangle code (\lean{IsLinearTriangleCode}) is a subspace whose nonzero
members contain triangles, and it is optimal
(\lean{IsOptimalLinearTriangleCode}) if its dimension is $\binom n2-m(n)$.

\paragraph{The dual problem.}
Families in which no difference of distinct members contains a triangle,
respectively an odd cycle, are \lean{IsTriangleFreeDiffFamily} and
\lean{IsOddCycleFreeDiffFamily}, with largest sizes \lean{D_K3} and
\lean{D_Codd}. A subspace with no triangle in any member is
\lean{IsLinearTriangleFreeFamily}; \lean{evenWeightSubspace}~$n$ holds the
graphs with an even number of edges.

\paragraph{Bipartitions.}
A bipartition $P$ of $[n]$ has cross pairs $E_P$ (\lean{crossEdges}) and
inside pairs (\lean{insideEdges}). It is balanced (\lean{IsBalancedPart})
if a side has $\fl{n/2}$ vertices, and then $|E_P|=m(n)$. For a set $S$ of
pairs, $\langle S\rangle$ (\lean{supportSubspace}) is the space of graphs
with all edges in $S$.

\paragraph{Symmetries.}
Permutations act on graphs by \lean{permGraph}; invariance of $V$ under
$\pi$ or a group $H$ is \lean{IsPermInvariant} or \lean{IsGroupInvariant}.
For an $H$-invariant set $S$ of pairs (\lean{IsEdgeSetInvariant}),
$\orb_H(S)$ (\lean{orbitCount}) is the number of $H$-orbits in $S$.
$\mathrm{Fix}(H)$ (\lean{fixedGraphs}) is the space of $H$-fixed graphs,
and Lean writes $U\cap V$ as \lean{min}. The weight (\lean{graphWeight})
is the number of edges; \lean{weightCount}~$V$~$w$ counts members of
weight $w$.

\paragraph{The count $\cI$.}
$\cI(G)$ (\lean{triIndepFinset}) is the set of subgraphs $S\subseteq G$
(\lean{IsSubgraph}) with at most one edge of each triangle of $G$
(\lean{IsTriangleIndep}; triangle-independent in~\cite{norinsun2016}).
Its size $I(G)=|\cI(G)|$ (\lean{triIndepCount}) is $2^{|E(G)|}$ if $G$ has
no triangle. $G$ is complete multipartite (\lean{IsCompleteMultipartite})
if non-adjacency is transitive, with parts (\lean{partOf}, \lean{parts})
its classes; $G-v$ is \lean{delVert}.

\section{Proofs of the Main Results}\label{sec:proofs}

We give the arguments that the Lean library formalizes (Mantel's theorem
included), and Proposition~\ref{prop:seventypes}.

\subsection{The upper bound and the codes}\label{ssec:values}

\begin{proposition}[Upper bound; Lean; the bound is known
  \cite{alon2023}]\label{prop:upper}
For every $n\ge 0$, $\MK(n)\le\MC(n)\le 2^{\binom n2-m(n)}$. If an
optimal linear triangle code on $[n]$ exists, then
$\MK(n)=\MC(n)=2^{\binom n2-m(n)}$.
\end{proposition}
\begin{proof}
A triangle code is an odd-cycle code. Take an odd-cycle code $C$ and a
balanced $P$. If $G\oplus X=H\oplus Y$ with $G,H\in C$ and
$X,Y\in\langle E_P\rangle$, then $G\oplus H=X\oplus Y$ is bipartite, so
$G=H$ and $X=Y$; the $|C|\,2^{m(n)}$ sums $G\oplus X$ are distinct. An optimal linear triangle code has
$2^{\binom n2-m(n)}$ members, and two distinct members sum to a nonzero
member.
\end{proof}

\begin{proposition}[Small values; Lean; known \cite{alon2023}]\label{prop:small}
For $3\le n\le 6$ the two numbers $\MK(n)$ and $\MC(n)$ are equal, and the values are $2$, $4$, $16$ and
$64$ for $n=3,4,5,6$.
\end{proposition}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Bases of three optimal linear triangle codes, on $0,\dots,6$ or
$0,\dots,7$; a word $\codeword{ab cd ...}$ lists the edges of a basis
graph. \texttt{compute.py} prints them from \texttt{Witnesses.lean}.}
\label{tab:bases}
\begin{tabular}{@{}p{0.32\textwidth}p{0.32\textwidth}p{0.32\textwidth}@{}}
\toprule
$n=7$, dimension $\val{dim7}$ & $n=8$, dimension $\val{dim8}$: code $V$ &
$n=8$, dimension $\val{dim8}$: code $W$\\
\midrule
\scriptsize\raggedright
\valtable{basis7_main}
&
\scriptsize\raggedright
\valtable{basis8_c7}
&
\scriptsize\raggedright
\valtable{basis8_t8}
\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:values}]
This also proves Proposition~\ref{prop:small}. By
Proposition~\ref{prop:upper} it suffices to give optimal linear triangle
codes for $3\le n\le 8$, of dimensions
$\val{dim3},\val{dim4},\val{dim5},\val{dim6},\val{dim7},\val{dim8}$.
Table~\ref{tab:bases} gives bases for $n=7,8$; for $3\le n\le 6$ (hex
masks, bit~$0$ the first lexicographic pair as in Box~1), the bases are
\valtable{prop8_masks}. Inside pairs of a balanced bipartition are pivots,
so the bases are independent; every nonzero subset-XOR contains a triangle
triple, checked by Lean and \texttt{compute.py} (block~1).
\end{proof}

\subsection{The dual problem}\label{ssec:dual}

For the lower bound of Theorem~\ref{thm:dual}, the $2^{m(n)}$ graphs of
$\langle E_P\rangle$, $P$ balanced, have bipartite differences. The upper
bound $\DK(n)\le 2^{m(n)}$ takes three lemmas and an induction.

\begin{lemma}[Compression; Lean]\label{lem:compression}
The maximum of $I(G)$ over all graphs $G$ on $[n]$ is $\DK(n)$, for every
$n\ge 0$.
\end{lemma}
\begin{proof}
If $S,S'\in\cI(G)$, then $S\oplus S'\subseteq E(G)$ has at most two edges
of each triangle of $G$, hence no triangle; so $\DK(n)\ge I(G)$.
Conversely let $\cF$ be admissible with $\DK(n)$ members. For a pair $e$,
replace each $A\in\cF$ with $e\in A$ and $A-e\notin\cF$ by $A-e$. The resulting
family has as many members and is admissible: take members $A'\ne B'$
coming from $A\ne B$. If both or neither changed, $A'\oplus B'=A\oplus B$.
Otherwise say $A'=A-e$ and $B'=B$; if $e\notin B$, then
$A'\oplus B'=(A\oplus B)-e$, and if $e\in B$, then $B-e\in\cF$, as $B$ did
not change, and $A'\oplus B'=A\oplus(B-e)$ with $A\ne B-e$. Repeating this over
all pairs lowers the total number of edges until $\cF$ is closed under
subgraphs; let $G$ be the union of its members. If $S\in\cF$ had two edges $e,f$ of a triangle $\{e,f,g\}$ of
$G$, then $\{e,f\}$ and $\{g\}$ would lie in $\cF$ and differ in the
triangle. So $\cF\subseteq\cI(G)$ and $\DK(n)\le I(G)$.
\end{proof}

\begin{lemma}[Symmetrization; Lean]\label{lem:zykov}
For every $n\ge 0$, some complete multipartite graph on $[n]$ attains
$\max_G I(G)$.
\end{lemma}
\begin{proof}
This is Zykov's symmetrization~\cite{pikhurkostadenyilma2017}. For
non-adjacent $u,v$ and $T\in\cI(G-u-v)$, let $f_u(T)$ be the number of
sets $X$ of edges at $u$ with $T\cup X\in\cI(G-v)$, and $f_v(T)$ likewise.
No triangle contains $u$ and $v$, so $I(G)=\sum_Tf_u(T)f_v(T)$. If $G_u$
gives $v$ the neighbors of $u$, and $G_v$ the reverse, then
$I(G_u)=\sum_Tf_u(T)^2$ and $I(G_v)=\sum_Tf_v(T)^2$, so
$2I(G)\le I(G_u)+I(G_v)$ and a maximizer $G$ yields a maximizer $G_u$.
In a maximizer, replace the non-neighbors of a vertex $u$ one by one by
copies of $u$, giving an independent set joined to all other vertices.
Repeat with a vertex outside the sets formed so far; its copies are
joined to those sets, so the sets persist, and $G$ ends complete
multipartite.
\end{proof}

\begin{lemma}[Deletion; Lean]\label{lem:deletion}
Let $n\ge 1$, let $G$ be a complete multipartite graph on $[n]$, and let
$v\in [n]$. Let $P_v$ be the part of $G$ containing $v$ and let
$Q_2,\dots,Q_r$ be the remaining parts of $G$. Then
\begin{equation}\label{eq:deletion}
  I(G)\le\Bigl(1+\sum_{j=2}^r(2^{|Q_j|}-1)\Bigr)\,I(G-v).
\end{equation}
\end{lemma}
\begin{proof}
For $S\in\cI(G)$, the edges of $S$ not at $v$ form a set in $\cI(G-v)$.
If $vx,vy\in S$, $x\ne y$, then $xy\notin E(G)$, else $vxy$ is a triangle
with two edges in $S$. So the neighbors of $v$ in $S$ lie in one part
other than that of $v$, giving the bracket in~\eqref{eq:deletion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
By Lemma~\ref{lem:compression} we show $I(G)\le 2^{m(n)}$ for every $G$ on
$n$ vertices, by induction on $n$, the case $n=0$ being clear. For
$n\ge 1$ put $k=\fl{n/2}$, so that $m(n)-m(n-1)=k$. By Lemma~\ref{lem:zykov},
$G$ is complete multipartite with parts $a=a_1\ge\dots\ge a_r\ge 1$. If
$r\le 2$, $G$ has no triangle and at most $m(n)$ edges. For $r\ge 3$, by
Lemma~\ref{lem:deletion} at a vertex of a part of size $a$ and induction,
it suffices to show
\begin{equation}\label{eq:need}
  L:=1+\sum_{j=2}^r(2^{a_j}-1)\le 2^k
\end{equation}
unless we bound $I(G)$ directly. As $L$ counts subsets of a set of $n-a$
vertices, $L\le 2^{n-a}$.

\emph{Case 1: $n-a\le k$.} Then $L\le 2^k$.

Otherwise $a\le n-k-1$. As $g(x)=(2^x-1)/x$ increases on integers
$x\ge 1$, $2^{a_j}-1\le a_jg(a)$ and
\begin{equation}\label{eq:gbound}
  L\le 1+(n-a)\,g(a).
\end{equation}
\emph{Claim:} for integers $A\ge 1$, $n\ge 2A+2$ and $1\le a\le A$,
$(n-a)g(a)\le(n-A)g(A)$. For $1\le x\le A-1$ we have $n-x\ge A+3\ge x+4$,
so $(n-x-1)/(n-x)\ge(x+3)/(x+4)$, while $g(x+1)/g(x)\ge(x+4)/(x+3)$: for
$x=1$ this is $3/2\ge 5/4$, and for $x\ge 2$ it follows from
$g(x+1)/g(x)\ge 2x/(x+1)$ and $2x(x+3)-(x+1)(x+4)=x^2+x-4>0$. So
$(n-x-1)g(x+1)\ge(n-x)g(x)$.

\emph{Case 2: $n=2k$.} Then $a\le k-1$, $k\ge 2$, and the claim
($A=k-1$) gives $L\le 1+\frac{k+1}{k-1}(2^{k-1}-1)$, which is $4$ for
$k=2$ and at most $2^k-1$ for $k\ge 3$.

\emph{Case 3: $n=2k+1$ and $a\le k-1$.} Then $k\ge 2$ and
$L\le 1+\frac{k+2}{k-1}(2^{k-1}-1)$, at most $2^k-1$ for $k\ge 4$ and
$17/2$ for $k=3$, so that $L\le 8$. For $k=2$, $G=K_5$; two edges of $K_5$
lie in a triangle exactly when they meet, so $\cI(K_5)$ is the set of
matchings and $I(K_5)=1+\val{k5_single}+\val{k5_double}=\val{ik5}\le
2^{m(5)}$.

\emph{Case 4: $n=2k+1$ and $a=k$.} Then $k\ge 1$, and the other parts
have sizes summing to $k+1$. If $a_2=k$, then $G=K_{1,k,k}$ with
singleton part $\{w\}$ and other parts $X,Y$, and its triangles are the
sets $wxy$. For $S\in\cI(G)$ the neighbors of $w$ in $S$ form a set
$X'\subseteq X$ or $Y'\subseteq Y$; given $X'$, the $k(k-|X'|)$ pairs $xy$
with $x\notin X'$ are free. Counting the empty set once,
\[
  I(G)=2\sum_{i=0}^k\binom ki 2^{k(k-i)}-2^{k^2}
      =2(2^k+1)^k-2^{k^2},
\]
and $I(G)\le 2^{k^2+k}$ is equivalent to $2(1+2^{-k})^k-1\le 2^k$. It holds
with equality for $k=1$, and for $k\ge 2$ as
$(1+2^{-k})^k\le e^{k/2^k}\le e^{1/2}<2$.
If $2\le a_2\le k-1$, then $k\ge 3$; as
$(2^x-1)+(2^y-1)\le 2^{x+y}-1$, $L\le 1+(2^{a_2}-1)+(2^{k+1-a_2}-1)$,
which is convex in $a_2$ and symmetric about $(k+1)/2$, hence at most
$1+3+(2^{k-1}-1)\le 2^k$. If $a_2=1$, then $k\ge 2$, as $k=1$ is the case
$K_{1,1,1}$, and $L=k+2\le 2^k$.

As $a\le n-k-1$ means $a\le k-1$ for even and $a\le k$ for odd $n$, the
cases are exhaustive.
\end{proof}

\begin{corollary}[Lemma~1 of \cite{alon2023} gives nothing more;
  Lean]\label{cor:lemma1}
For every $n\ge 0$ and for $\cF=\Kt$ and $\cF=\Codd$, the inequality
$M_{\cF}(n)\,D_{\cF}(n)\le 2^{\binom n2}$ is equivalent to
$M_{\cF}(n)\le 2^{\binom n2-m(n)}$, and for $3\le n\le 8$ it is an
equality.
\end{corollary}
\begin{proof}
Insert $D_{\cF}(n)=2^{m(n)}$; for $3\le n\le 8$ use
Theorem~\ref{thm:values} and Proposition~\ref{prop:small}.
\end{proof}

\subsection{Linear families in the dual problem}\label{ssec:lindual}

\begin{proof}[Proof of Theorem~\ref{thm:lindual}]
Write $x_e\colon S\to\FF$ for the coordinate at the pair $e$, and $H$ for
the set of $e$ with $x_e\ne 0$. For a triangle $\{e,f,g\}\subseteq H$, the image
$U$ of $S$ under $(x_e,x_f,x_g)$ avoids $(1,1,1)$ and no coordinate
vanishes on it. So $\dim U=2$ and $U=\ker\ell$ with $\ell(1,1,1)=1$; as
$\ell$ is a coordinate or the sum of all three, it is the sum, and
$x_e+x_f+x_g=0$ on $S$.

Choose a smallest $K\subseteq H$ with $S\to\FF^K$ injective. A
triangle $\{e,f,g\}\subseteq K$ would give $x_e=x_f+x_g$, so that
$K\smallsetminus\{e\}$ would do. So $K$ has no triangle, and by
Mantel's theorem~\cite{mantel1907}, $\dim S\le|K|\le m(n)$.

All subgraphs of a complete bipartite graph with $m(n)$ edges form such a
family of dimension $m(n)$. Conversely, if $\dim S=m(n)$, then
$S\to\FF^K$ is bijective, and by the equality case of Mantel's theorem
$K=E_P$ for a balanced $P$. If $H=K$, then $S$ is the family of all
subgraphs of $K$; for $n\le 2$ this holds trivially. For $n\ge 4$, a pair
$ab\in H\smallsetminus K$ has its ends on one side, and the other side has
vertices $y\ne z$. The triangles $aby$ and $abz$ lie in $H$, so
$x_{ay}+x_{by}=x_{ab}=x_{az}+x_{bz}$ on $S$, a relation among four
coordinates in $K$ that contradicts surjectivity. So $H=K$.
\end{proof}

For $n=3$ the \valword{lin3} linear families of dimension $m(3)=2$ are the
subgraph families of the paths with two edges and
\lean{evenWeightSubspace}~$3$ (\lean{paper_lindual_n3}). Block~4 of
\texttt{compute.py} finds \val{lin3}, \val{lin4} and \val{lin5} for
$n=3,4,5$, the last two being the numbers of balanced complete bipartite
graphs.

\subsection{Symmetries}\label{ssec:symmetry}

\begin{lemma}[Complement; Lean]\label{lem:complement}
Let $V$ be an optimal linear triangle code on $[n]$ and let $P$ be a
balanced bipartition. The space of all graphs on $[n]$ is the direct sum
of $V$ and $\langle E_P\rangle$, and every prescribed set of inside pairs
is the set of inside pairs of some member of $V$.
\end{lemma}
\begin{proof}
A graph in $V\cap\langle E_P\rangle$ is bipartite and in $V$, hence empty,
and the dimensions add up to $\binom n2$. For the second part, write a
graph with the prescribed inside pairs as a member of $V$ plus a graph in
$\langle E_P\rangle$, which has no inside pairs.
\end{proof}

\begin{lemma}[Orbits; Lean]\label{lem:orbit}
Let $H$ be a group of permutations of $[n]$, let $V$ be an $H$-invariant
optimal linear triangle code on $[n]$, and let $P$ be a balanced
bipartition such that $E_P$ is $H$-invariant. Then
\[
  \dim(V\cap\mathrm{Fix}(H))+\orb_H(E_P)=\orb_H(\text{all pairs}).
\]
If $S$ is an $H$-invariant set of pairs that forms a graph without a
triangle, then $\orb_H(S)\le\orb_H(E_P)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:complement} and the $H$-invariance of $V$ and
$\langle E_P\rangle$, $\mathrm{Fix}(H)$ is the direct sum of $V\cap\mathrm{Fix}(H)$
and $\langle E_P\rangle\cap\mathrm{Fix}(H)$. For an $H$-invariant set $S$ of
pairs, the graphs in $\langle S\rangle$ fixed by $H$ are the unions of
$H$-orbits in $S$, of dimension $\orb_H(S)$; this gives the equation. If
$S$ has no triangle, then $\langle S\rangle\cap V=0$, so
$\orb_H(S)+\dim(V\cap\mathrm{Fix}(H))\le\orb_H(\text{all pairs})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:symmetry}]
(i) Let $V$ be invariant under $\tau=(a\,b)$. For $G\in V$, the graph
$G\oplus\tau(G)\in V$ has no edge fixed by $\tau$, so all its edges join
$\{a,b\}$ to the rest; it is bipartite, hence empty, and $\tau$ fixes
every $G\in V$. As $n\ge 5$, a balanced bipartition has $a$, $b$ and some
$x$ on one side, and by Lemma~\ref{lem:complement} some $G\in V$ contains
$ax$ but not $bx$, a contradiction.

(ii) Let $H$ be generated by $(a\,b\,c)$. If $a,b,c$ lie on a side of size
$s$ and the other side has size $t=n-s$, then $E_P$ is $H$-invariant with
$\orb_H(E_P)=(s-3)t+t=(s-2)t$. For $n=2k$, $k\ge 3$, $s=k$ (balanced)
gives $k(k-2)$ orbits and $s=k+1$ gives $(k-1)^2=k(k-2)+1$; for $n=2k+1$,
$k\ge 3$, the balanced $s=k$ and $s=k+1$ give $k^2-k-2$ and $k^2-k$. Both
contradict Lemma~\ref{lem:orbit}, with $S$ the cross pairs of the second.

(iii) Let $n=2k+1$, $k\ge 3$, and $H=\langle(a\,b)(c\,d)\rangle$. With
$a,b,c,d$ on the side of size $k+1$, $(k-3)k$ cross pairs are fixed and
$4k$ pair up, giving $k^2-k$ orbits. With $a,b$ on one side and $c,d$ on the
other, the $(k-1)(k-2)$ cross pairs meeting none of $a,b,c,d$ are fixed
and the rest pair up, so there are
$\frac12\bigl(k(k+1)+(k-1)(k-2)\bigr)=k^2-k+1$ orbits, which contradicts
Lemma~\ref{lem:orbit}.
\end{proof}

\begin{proposition}[Powers at $n=7$; Lean]\label{prop:forbidden}
Let $V$ be an optimal linear triangle code on $7$ vertices and $\pi$ a
permutation of the vertices. If some power of $\pi$ is a transposition, a
$3$-cycle, or a product of two disjoint transpositions, then $V$ is not
invariant under $\pi$.
\end{proposition}
\begin{proof}
A code invariant under $\pi$ is invariant under its powers; apply
Theorem~\ref{thm:symmetry} with $n=7$.
\end{proof}

\subsection{Codes on seven and eight vertices}\label{ssec:seven}

\begin{proposition}[Symmetric codes on seven vertices; Lean]\label{prop:sevensym}
For each $r\in\{3,5,6\}$ there are a permutation of order $r$ of the
$7$ vertices and an optimal linear triangle code on $7$ vertices that is
invariant under it.
\end{proposition}
\begin{proof}
For $(0\,1\,2)(4\,5\,6)$ (order~$3$), $(0\,1\,2\,3\,4)$ (order~$5$) and
$(0\,1\,2\,3\,4\,5)$ (order~$6$), take the binary span of all cyclic
translates of the hex seed masks (Box~1 bit order): \valtable{prop16_seeds}.
Each spans a $9$-dimensional invariant code whose \val{nonzero7} nonzero
subset-XORs contain a triangle triple, checked as in
Theorem~\ref{thm:values}.
\end{proof}

\begin{proposition}[Cycle types on seven vertices;
  Lean]\label{prop:seventypes}
A permutation of $7$ vertices leaves some optimal linear triangle code on
$7$ vertices invariant if and only if its cycle type is $1^7$, $2^3\,1$,
$3^2\,1$, $5\,1^2$ or $6\,1$.
\end{proposition}
\begin{proof}
Of the \val{cycle_types7} cycle types, Proposition~\ref{prop:forbidden}
leaves \valword{types_left}: $1^7$, $2^3\,1$, $3^2\,1$, $5\,1^2$, $6\,1$
and $7$. The first five occur by Theorem~\ref{thm:values},
Proposition~\ref{prop:sevensym} and, for $2^3\,1$, the cube of the
$6$-cycle; conjugate permutations leave isomorphic codes invariant.

For a $7$-cycle $\pi$ no invariant code exists. A $\pi$-invariant code
$V$ is a module over $\FF[x]/(x^7-1)$, and
$x^7-1=(x-1)(x^3+x+1)(x^3+x^2+1)$ over $\FF$. The \val{edges7} pairs form
three $\pi$-orbits, the pairs at distance $1$, $2$ and $3$, each a
triangle-free $7$-cycle. So the graph space is the sum of the fixed graphs,
of dimension $3$, and two summands $W_1$, $W_2$ of dimension $9$, each
killed by a cubic factor and $3$-dimensional over $\mathbb{F}_8$. If
$\dim V=9$, then $V$ is the sum of its parts in the three summands and
$9=t+3a+3b$, where $t\le 3$ is the dimension of the fixed graphs in $V$ and
$0\le a,b\le 3$ are the $\mathbb{F}_8$-dimensions of its parts in $W_1$ and
$W_2$. So $t\in\{0,3\}$, and $t=3$ puts a $7$-cycle in $V$. If $t=0$, then
$a+b=3$. If $a=3$ or $b=3$, then $V$ contains some $W_i$, which contains the
image of the edge $\{0,1\}$ under the projection onto $W_i$, a nonzero sum
of four edges at distance $1$, hence a graph without a triangle. Otherwise
$\{a,b\}=\{1,2\}$. The reflection $i\mapsto -i$ of the vertices exchanges the
two cubic factors and maps invariant codes to invariant codes, so we may take
$a=2$ and $b=1$: the part in $W_1$ is a plane of $\mathbb{F}_8^3$ and the part
in $W_2$ a line. As $\mathbb{F}_8^3$ has \val{lines8} lines and
\val{planes8} planes, there are \val{sym_pairs} such pairs. Of the planes,
\val{planes_free} already contain a nonzero graph without a triangle, and of
the lines \val{lines_free}, which excludes every pair that uses one of them.
For each of the remaining
$(\val{planes8}-\val{planes_free})(\val{lines8}-\val{lines_free})=\val{rest_pairs}$
pairs, the sum of
the two parts contains a nonzero graph without a triangle. The Lean kernel
checks an explicit such graph for each pair in the module
\lean{SevenTypes}, and block~6 of \texttt{compute.py} finds one by search.
\end{proof}

\begin{proposition}[A weight distribution; Lean]\label{prop:weights}
There is an optimal linear triangle code on $8$ vertices all of whose
members have an even number of edges, with the following numbers of
members of each weight: one each of weights $0$ and $28$, none of weights
$2$ and $26$, $7$ each of weights $4$ and $24$, $14$ each of weights $6$
and $22$, $105$ each of weights $8$ and $20$, $336$ each of weights $10$
and $18$, $847$ each of weights $12$ and $16$, and $1476$ of weight
$14$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:twocodes} and
  Proposition~\ref{prop:weights}]
Take $V$, $W$ from Table~\ref{tab:bases} and
$\pi=(0\,1\,2\,3\,4\,5\,6)$. Dimension, triangles, invariance, the members
of weight $4$ and $K_8\in V\cap W$ are finite checks. Vertex permutations
preserve weights, so $\sigma(V)\ne W$ as $\val{w_v_4}\ne\val{w_w_4}$;
Proposition~\ref{prop:weights} lists the weights of $V$.
\end{proof}

\begin{remark}[The members with four edges]\label{rem:fano}
The \val{w_v_4} members of $V$ of weight $4$ are the lines
$\{i,i+1,i+5\}$ ($i$ modulo $7$) of a Fano plane, each with the edge
$\{i+3,7\}$.
\end{remark}

\section{Computational Verification}\label{sec:computation}

\paragraph{The Lean build.}
The library \lean{TriangleFreeCodeCap} builds with Lean~4 version
\texttt{4.35.0} and Mathlib \texttt{v4.35.0}, without \lean{native_decide}
or \lean{sorry}. Its module \lean{PaperMaxLean} imports
\lean{PaperDraft1}, \lean{LinearDual} and \lean{DualCapacity}; together
with \lean{SevenTypes} it states \valratio{main_lean_share} main theorems
and \valratio{all_lean_share} numbered claims. \lean{Verify.lean} prints the
axioms of all \val{lean_decl_total} explicitly queried declarations of the
closure
(\lean{Basic}, \lean{SymmetryNoGo}, \lean{Witnesses} and the four modules
above); each uses only \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. The commands, in \lean{lean/} of the finding, are
\texttt{lake build} \lean{TriangleFreeCodeCap} and
\texttt{lake env lean} \lean{TriangleFreeCodeCap/Verify.lean}. The
printout \lean{axioms.out} comes from the author's machine; no
third-party replay has been run.

\paragraph{Exact replay.}
\texttt{compute.py} reads only \texttt{data/\allowbreak{}Witnesses.lean} and
\texttt{data/\allowbreak{}axioms.out} and ends \texttt{compute.out} with \texttt{RECOMPUTE: PASS}. Block~1 checks the
codes (\val{mk3_5}, \val{mk3_6}, \val{mk3_7} and \val{mk3_8} members for
$n=5,\dots,8$, so $\MC(8)=\val{mc_8}$), block~2 invariance and weights. Block~3 finds $\max I=2^{m(n)}$ over all graphs for $n\le 6$ (attained
for $4\le n\le 6$ only by the \val{bal4}, \val{bal5} and \val{bal6}
balanced complete bipartite graphs) and over the \val{parts7} and
\val{parts8} complete multipartite graphs for $n=7,8$. It also checks
$I(K_{1,k,k})$ for $k\le 4$ (\val{k1kk_1}, \val{k1kk_2}, \val{k1kk_3},
\val{k1kk_4}), \eqref{eq:need} for the \val{deletion_parts} partitions of
$n\le\val{max_part_n}$ into at least three parts other than $1^5$ and
$(k,k,1)$, $g(x+1)/g(x)$ for $x\le\val{max_g_a}$, and the $K_{1,k,k}$
inequality for $k\le\val{max_k1kk_k}$. Blocks~4 and~5 check linear
families for $n\le 5$ and orbit counts for $n\le\val{orbit_n_max}$ and odd
$n\le\val{double_n_max}$; block~6 re-derives the case split of
Proposition~\ref{prop:seventypes} and excludes all \val{submods} submodules
of the $7$-cycle case, a check of the Lean proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap} ($351$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $17$ of $17$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 17/17 exact (automated check only). External artifact replay: 1 of 1 recorded.
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{de7183b319218585a4cc83b0c4f1e116b8eccec959e6b9fd70ab3cf475de61b5}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($50$ definitions, $17$ theorem signatures), $11$ of $11$ hypothesis-satisfiability checks and $4$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/alon-korner-triangle-free-code-capacity}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:values}: Seven and eight vertices; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}values} \\
Theorem~\ref{thm:dual}: The dual problem; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}dual} \\
Theorem~\ref{thm:lindual}: Linear families in the dual problem; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}lindual} \\
Theorem~\ref{thm:symmetry}: Symmetries that optimal codes do not have; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}symmetry} \\
Theorem~\ref{thm:twocodes}: Two codes on eight vertices; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}two\_\allowbreak{}codes} \\
Proposition~\ref{prop:upper}: Upper bound; Lean; the bound is known \cite{alon2023} & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}upper} \\
Proposition~\ref{prop:small}: Small values; Lean; known \cite{alon2023} & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}small} \\
Lemma~\ref{lem:compression}: Compression; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}compression} \\
Lemma~\ref{lem:zykov}: Symmetrization; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}zykov} \\
Lemma~\ref{lem:deletion}: Deletion; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}deletion} \\
Corollary~\ref{cor:lemma1}: Lemma~1 of \cite{alon2023} gives nothing more; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}cor\_\allowbreak{}lemma1} \\
Lemma~\ref{lem:complement}: Complement; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}complement} \\
Lemma~\ref{lem:orbit}: Orbits; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}orbit} \\
Proposition~\ref{prop:forbidden}: Powers at $n=7$; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}no\_\allowbreak{}perm\_\allowbreak{}with\_\allowbreak{}forbidden\_\allowbreak{}pow\_\allowbreak{}n7} \\
Proposition~\ref{prop:sevensym}: Symmetric codes on seven vertices; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}symmetric\_\allowbreak{}seven} \\
Proposition~\ref{prop:seventypes}: Cycle types on seven vertices; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}seven\_\allowbreak{}types} \\*
Proposition~\ref{prop:weights}: A weight distribution; Lean & Lean kernel & \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap.\allowbreak{}paper\_\allowbreak{}weights} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{The source.}
Alon et al.~\cite{alon2023} define $M_{\cF}(n)$ and $D_{\cF}(n)$ and prove
$M_{\cF}(n)D_{\cF}(n)\le 2^{\binom n2}$ (Lemma~1); the proof of
Proposition~\ref{prop:upper} is their Remark~1 for bipartite graphs and
gives their Proposition~9 for $\Kt$ and $\Codd$. The dual values for
$3\le n\le 6$ ($\DK$) and $3\le n\le 7$ ($\DC$) follow from the paragraph
after their Lemma~1 with Proposition~9 and Propositions~14--17, and their
Remark~6 gives the dual value asymptotically. We use the numbering of
arXiv version~3. Bai, Gao, Ma and Wu~\cite{baigaomawu2023} prove asymptotic
results on such codes, and Versteegen~\cite{versteegen2024} compares linear
and general codes in which no difference is a copy of a given graph.
Alon's survey~\cite{alon2026} was read in an author's copy for Draft~1. It
says that determining the largest families whose differences all contain a copy
of $L$ precisely ``is open, even for relatively simple graphs $L$ like a
triangle''. Of the published version we checked only the metadata and the
abstract.

\paragraph{The count of Theorem~\ref{thm:dual}.}
Balogh~\cite{balogh2006} fixed a $2$-coloring of $K_{k+1}$ using both
colors and determined, for large $n$, the largest number of $2$-colorings
of the edges of an $n$-vertex graph with no copy colored this way. We read
only his abstract. By Section~1.2 and Table~1
of~\cite{guptapehovapowierskistaden2025}, which index by $K_k$ and
$t_{k-1}$, the maximum is $2^{t_k(n)}$, where $t_k(n)$ is the largest
number of edges of an $n$-vertex graph without $K_{k+1}$. Take $k=2$ and
the pattern with two red edges and one blue edge: a set in $\cI(G)$,
colored red with the rest of $E(G)$ blue, avoids it. So $I(G)\le 2^{m(n)}$
for large $n$, and Lemma~\ref{lem:compression} gives $\DK(n)$. Our proof
holds for every $n$ and uses no regularity lemma. Gupta, Pehova,
Powierski and Staden~\cite{guptapehovapowierskistaden2025} survey such
counts; Pikhurko, Staden and Yilma~\cite{pikhurkostadenyilma2017} use
Zykov symmetrization in the proof of their Theorem~2, which
Lemma~\ref{lem:zykov} follows. Hoppen, Lefmann and
Schmidt~\cite{hoppenlefmannschmidt2022} treat two-colored triangles without
fixed colors for large $n$, and Norin and Sun~\cite{norinsun2016} study the
largest set in $\cI(G)$, not the number of such sets.

\paragraph{Linear families.}
Beers and Botnan~\cite{beersbotnan2025} bound the first Betti number of the
flag complex of a graph on $n$ vertices by that of the balanced complete
bipartite graph (their Theorem~10 with $k=1$), with equality only for that
graph (their Proposition~24, whose proof removes an edge of a triangle
through their Proposition~22). As printed, the equality case fails for
$n=2,3$, where every graph has first Betti number zero. As the coordinates of a
linear family satisfy $x_e+x_f+x_g=0$ on the union of its members, the
dimension bound of Theorem~\ref{thm:lindual} also follows from their
inequality; they do not discuss families of graphs. They derive their
Theorem~10 from Theorem~3.4 of Kozlov~\cite{kozlov1997} on convex hulls of
Betti vectors. Mantel's theorem~\cite{mantel1907}, of which we checked the
zbMATH record only, is proved with its equality case in the Lean library.

\paragraph{What was searched.}
The prior-work search of Draft~2 (\path{prior-work-search/search-report.md},
tool checks in \path{prior-work-search/check.out}) covered Google Scholar through a keyed
provider, CORE, OEIS, arXiv, zbMATH Open, Semantic Scholar, MathOverflow,
Mathematics Stack Exchange, Zenodo, DataCite, GitHub and the Formal
Conjectures repository. Not searched: OpenAlex, which refused requests;
papers citing~\cite{beersbotnan2025} on Semantic Scholar; MathSciNet;
books; paywalled sources, including the full texts of~\cite{balogh2006},
the published~\cite{alon2026} and the original print
of~\cite{mantel1907}. Draft~3 read the open full texts of the other nine
cited works. The values of $\MK(7)$, $\MK(8)$ and $\MC(8)$, the exact dual
value for every $n$, the linear extremal families as families of graphs,
and Theorems~\ref{thm:symmetry} and~\ref{thm:twocodes} were not found in
the searches logged.

\paragraph{Open questions.}
Open questions remain: (i)~whether $\MK(9)=2^{\val{edges9}-\val{m9}}$,
that is, whether a triangle code with $2^{\val{dim9}}$ members on $9$
vertices exists; (ii)~Problem~4 of~\cite{alon2023} for all $n$; and
(iii)~review by a human mathematician.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

The Lean~4 library \texttt{Triangle\penalty5000{}Free\penalty5000{}Code\penalty5000{}Cap} (with
\lean{PaperMaxLean.lean}, \lean{SevenTypes.lean} and \lean{Verify.lean}, whose
\texttt{\#print axioms} commands give the axiom printout) is public at
\url{https://github.com/mathdiscoveries/alon-korner-triangle-free-code-capacity}.
The companion page
\url{https://mathdiscoveries.org/results/alon-korner-triangle-free-code-capacity}
posts this manuscript with an archive holding \texttt{compute.py}, its
inputs and its output \texttt{compute.out}, the figure scripts, the
checked-reference list and the trust-boundary ledgers.

Generated and checked by AI research systems. No human mathematician has yet refereed the proof.
The finding first stated the dual-problem results without proofs.
Draft~1, written by one AI model family and audited and blind-refereed by
a disjoint family, supplied the written proofs and the enumeration behind
Proposition~\ref{prop:seventypes}. Draft~2, produced by a distinct model
family and audited and blind-refereed by another disjoint family, added
the modules \lean{LinearDual}, \lean{DualCapacity} and \lean{PaperMaxLean},
which prove all six dual-problem statements in pure-kernel Lean. Draft~3
was a condensation. This Draft~4 adds the module \lean{SevenTypes}, written by a
third model family, which proves Proposition~\ref{prop:seventypes} in
pure-kernel Lean, so that all \valratio{all_lean_share} numbered claims
are proved in Lean; the draft is authored and blind-refereed by disjoint AI
model families. The Lean
kernel checks the statements marked Lean against the definitions printed
in Section~\ref{sec:trust-boundary}, and the statement audit of that
section compares these definitions with the prose.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{all_lean_share}{17 of 17}{%
  \ifstrequal{#1}{bal4}{3}{%
  \ifstrequal{#1}{bal5}{10}{%
  \ifstrequal{#1}{bal6}{10}{%
  \ifstrequal{#1}{bip3}{3}{%
  \ifstrequal{#1}{bip4}{3}{%
  \ifstrequal{#1}{bip5}{10}{%
  \ifstrequal{#1}{cycle_types7}{15}{%
  \ifstrequal{#1}{deletion_parts}{28{,}358}{%
  \ifstrequal{#1}{dim3}{1}{%
  \ifstrequal{#1}{dim4}{2}{%
  \ifstrequal{#1}{dim5}{4}{%
  \ifstrequal{#1}{dim6}{6}{%
  \ifstrequal{#1}{dim7}{9}{%
  \ifstrequal{#1}{dim8}{12}{%
  \ifstrequal{#1}{dim9}{16}{%
  \ifstrequal{#1}{double_n_max}{21}{%
  \ifstrequal{#1}{edges7}{21}{%
  \ifstrequal{#1}{edges8}{28}{%
  \ifstrequal{#1}{edges9}{36}{%
  \ifstrequal{#1}{ik5}{26}{%
  \ifstrequal{#1}{k1kk_1}{4}{%
  \ifstrequal{#1}{k1kk_2}{34}{%
  \ifstrequal{#1}{k1kk_3}{946}{%
  \ifstrequal{#1}{k1kk_4}{101{,}506}{%
  \ifstrequal{#1}{k5_double}{15}{%
  \ifstrequal{#1}{k5_single}{10}{%
  \ifstrequal{#1}{lean_decl_total}{351}{%
  \ifstrequal{#1}{lin3}{4}{%
  \ifstrequal{#1}{lin4}{3}{%
  \ifstrequal{#1}{lin5}{10}{%
  \ifstrequal{#1}{lines8}{73}{%
  \ifstrequal{#1}{lines_free}{7}{%
  \ifstrequal{#1}{m7}{12}{%
  \ifstrequal{#1}{m8}{16}{%
  \ifstrequal{#1}{m9}{20}{%
  \ifstrequal{#1}{main_lean_share}{5 of 5}{%
  \ifstrequal{#1}{max_g_a}{59}{%
  \ifstrequal{#1}{max_g_n}{60}{%
  \ifstrequal{#1}{max_k1kk_k}{60}{%
  \ifstrequal{#1}{max_part_n}{30}{%
  \ifstrequal{#1}{mc_7}{512}{%
  \ifstrequal{#1}{mc_8}{4096}{%
  \ifstrequal{#1}{mk3_3}{2}{%
  \ifstrequal{#1}{mk3_4}{4}{%
  \ifstrequal{#1}{mk3_5}{16}{%
  \ifstrequal{#1}{mk3_6}{64}{%
  \ifstrequal{#1}{mk3_7}{512}{%
  \ifstrequal{#1}{mk3_8}{4096}{%
  \ifstrequal{#1}{nonzero7}{511}{%
  \ifstrequal{#1}{orbit_n_max}{20}{%
  \ifstrequal{#1}{parts7}{15}{%
  \ifstrequal{#1}{parts8}{22}{%
  \ifstrequal{#1}{planes8}{73}{%
  \ifstrequal{#1}{planes_free}{49}{%
  \ifstrequal{#1}{rest_pairs}{1584}{%
  \ifstrequal{#1}{submods}{10{,}660}{%
  \ifstrequal{#1}{sym_pairs}{5329}{%
  \ifstrequal{#1}{tri7}{35}{%
  \ifstrequal{#1}{tri8}{56}{%
  \ifstrequal{#1}{types_left}{6}{%
  \ifstrequal{#1}{w_v_0}{1}{%
  \ifstrequal{#1}{w_v_10}{336}{%
  \ifstrequal{#1}{w_v_12}{847}{%
  \ifstrequal{#1}{w_v_14}{1476}{%
  \ifstrequal{#1}{w_v_16}{847}{%
  \ifstrequal{#1}{w_v_18}{336}{%
  \ifstrequal{#1}{w_v_2}{0}{%
  \ifstrequal{#1}{w_v_20}{105}{%
  \ifstrequal{#1}{w_v_22}{14}{%
  \ifstrequal{#1}{w_v_24}{7}{%
  \ifstrequal{#1}{w_v_26}{0}{%
  \ifstrequal{#1}{w_v_28}{1}{%
  \ifstrequal{#1}{w_v_4}{7}{%
  \ifstrequal{#1}{w_v_6}{14}{%
  \ifstrequal{#1}{w_v_8}{105}{%
  \ifstrequal{#1}{w_w_0}{1}{%
  \ifstrequal{#1}{w_w_10}{420}{%
  \ifstrequal{#1}{w_w_12}{861}{%
  \ifstrequal{#1}{w_w_14}{1322}{%
  \ifstrequal{#1}{w_w_2}{0}{%
  \ifstrequal{#1}{w_w_4}{0}{%
  \ifstrequal{#1}{w_w_6}{7}{%
  \ifstrequal{#1}{w_w_8}{98}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bal4}{three}{%
  \ifstrequal{#1}{bal5}{ten}{%
  \ifstrequal{#1}{bal6}{ten}{%
  \ifstrequal{#1}{bip3}{three}{%
  \ifstrequal{#1}{bip4}{three}{%
  \ifstrequal{#1}{bip5}{ten}{%
  \ifstrequal{#1}{cycle_types7}{fifteen}{%
  \ifstrequal{#1}{deletion_parts}{twenty-eight thousand three hundred fifty-eight}{%
  \ifstrequal{#1}{dim3}{one}{%
  \ifstrequal{#1}{dim4}{two}{%
  \ifstrequal{#1}{dim5}{four}{%
  \ifstrequal{#1}{dim6}{six}{%
  \ifstrequal{#1}{dim7}{nine}{%
  \ifstrequal{#1}{dim8}{twelve}{%
  \ifstrequal{#1}{dim9}{sixteen}{%
  \ifstrequal{#1}{double_n_max}{twenty-one}{%
  \ifstrequal{#1}{edges7}{twenty-one}{%
  \ifstrequal{#1}{edges8}{twenty-eight}{%
  \ifstrequal{#1}{edges9}{thirty-six}{%
  \ifstrequal{#1}{ik5}{twenty-six}{%
  \ifstrequal{#1}{k1kk_1}{four}{%
  \ifstrequal{#1}{k1kk_2}{thirty-four}{%
  \ifstrequal{#1}{k1kk_3}{nine hundred forty-six}{%
  \ifstrequal{#1}{k1kk_4}{one hundred one thousand five hundred six}{%
  \ifstrequal{#1}{k5_double}{fifteen}{%
  \ifstrequal{#1}{k5_single}{ten}{%
  \ifstrequal{#1}{lean_decl_total}{three hundred fifty-one}{%
  \ifstrequal{#1}{lin3}{four}{%
  \ifstrequal{#1}{lin4}{three}{%
  \ifstrequal{#1}{lin5}{ten}{%
  \ifstrequal{#1}{lines8}{seventy-three}{%
  \ifstrequal{#1}{lines_free}{seven}{%
  \ifstrequal{#1}{m7}{twelve}{%
  \ifstrequal{#1}{m8}{sixteen}{%
  \ifstrequal{#1}{m9}{twenty}{%
  \ifstrequal{#1}{max_g_a}{fifty-nine}{%
  \ifstrequal{#1}{max_g_n}{sixty}{%
  \ifstrequal{#1}{max_k1kk_k}{sixty}{%
  \ifstrequal{#1}{max_part_n}{thirty}{%
  \ifstrequal{#1}{mc_7}{five hundred twelve}{%
  \ifstrequal{#1}{mc_8}{four thousand ninety-six}{%
  \ifstrequal{#1}{mk3_3}{two}{%
  \ifstrequal{#1}{mk3_4}{four}{%
  \ifstrequal{#1}{mk3_5}{sixteen}{%
  \ifstrequal{#1}{mk3_6}{sixty-four}{%
  \ifstrequal{#1}{mk3_7}{five hundred twelve}{%
  \ifstrequal{#1}{mk3_8}{four thousand ninety-six}{%
  \ifstrequal{#1}{nonzero7}{five hundred eleven}{%
  \ifstrequal{#1}{orbit_n_max}{twenty}{%
  \ifstrequal{#1}{parts7}{fifteen}{%
  \ifstrequal{#1}{parts8}{twenty-two}{%
  \ifstrequal{#1}{planes8}{seventy-three}{%
  \ifstrequal{#1}{planes_free}{forty-nine}{%
  \ifstrequal{#1}{rest_pairs}{one thousand five hundred eighty-four}{%
  \ifstrequal{#1}{submods}{ten thousand six hundred sixty}{%
  \ifstrequal{#1}{sym_pairs}{five thousand three hundred twenty-nine}{%
  \ifstrequal{#1}{tri7}{thirty-five}{%
  \ifstrequal{#1}{tri8}{fifty-six}{%
  \ifstrequal{#1}{types_left}{six}{%
  \ifstrequal{#1}{w_v_0}{one}{%
  \ifstrequal{#1}{w_v_10}{three hundred thirty-six}{%
  \ifstrequal{#1}{w_v_12}{eight hundred forty-seven}{%
  \ifstrequal{#1}{w_v_14}{one thousand four hundred seventy-six}{%
  \ifstrequal{#1}{w_v_16}{eight hundred forty-seven}{%
  \ifstrequal{#1}{w_v_18}{three hundred thirty-six}{%
  \ifstrequal{#1}{w_v_2}{zero}{%
  \ifstrequal{#1}{w_v_20}{one hundred five}{%
  \ifstrequal{#1}{w_v_22}{fourteen}{%
  \ifstrequal{#1}{w_v_24}{seven}{%
  \ifstrequal{#1}{w_v_26}{zero}{%
  \ifstrequal{#1}{w_v_28}{one}{%
  \ifstrequal{#1}{w_v_4}{seven}{%
  \ifstrequal{#1}{w_v_6}{fourteen}{%
  \ifstrequal{#1}{w_v_8}{one hundred five}{%
  \ifstrequal{#1}{w_w_0}{one}{%
  \ifstrequal{#1}{w_w_10}{four hundred twenty}{%
  \ifstrequal{#1}{w_w_12}{eight hundred sixty-one}{%
  \ifstrequal{#1}{w_w_14}{one thousand three hundred twenty-two}{%
  \ifstrequal{#1}{w_w_2}{zero}{%
  \ifstrequal{#1}{w_w_4}{zero}{%
  \ifstrequal{#1}{w_w_6}{seven}{%
  \ifstrequal{#1}{w_w_8}{ninety-eight}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{all_lean_share}{17 of 17}{%
  \ifstrequal{#1}{main_lean_share}{5 of 5}{%
  \textbf{[MISSING RATIO: #1]}}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{basis7_main}{%
\codeword{01 04 14}
\codeword{02 05 06 26}
\codeword{03 06 12 13 14 24}
\codeword{03 05 13 14 15 16 23 25 26 34}
\codeword{03 05 06 13 15 26 35}
\codeword{05 13 16 36}
\codeword{04 06 14 15 16 23 45}
\codeword{04 05 06 13 14 15 23 24 25 46}
\codeword{03 13 15 24 25 26 56}
  }{%
  \ifstrequal{#1}{basis8_c7}{%
\codeword{01 05 15 37}
\codeword{02 05 06 16 17 24 25 34 35 37}
\codeword{03 04 07 15 17 37}
\codeword{12 14 15 16 17 27}
\codeword{04 07 13 14 26 27 34 36}
\codeword{05 06 16 17 23 24 26 27 34 35}
\codeword{07 24 25 45}
\codeword{04 06 27 46}
\codeword{14 15 17 26 27 47}
\codeword{17 35 36 56}
\codeword{04 07 15 17 25 26 27 57}
\codeword{04 07 26 27 36 67}
  }{%
  \ifstrequal{#1}{basis8_t8}{%
\codeword{01 07 15 16 17 24 26 27 34 36}
\codeword{02 04 16 24 26 36}
\codeword{03 05 24 25 26 35}
\codeword{04 05 12 14 16 17 24 25 26 27 34 35}
\codeword{05 13 15 16 25 36}
\codeword{15 16 23 25 26 27 34 35}
\codeword{04 14 24 34 35 36 37 45}
\codeword{05 14 16 24 25 26 36 46}
\codeword{04 05 06 07 14 27 36 47}
\codeword{04 06 07 14 15 16 26 27 34 36 37 56}
\codeword{04 07 24 25 26 27 34 36 37 57}
\codeword{04 06 07 15 17 25 26 27 34 35 36 67}
  }{%
  \ifstrequal{#1}{prop16_seeds}{order 3: \texttt{8380}, \texttt{320a}, \texttt{48047}; order 5: \texttt{10a0b0}, \texttt{1d21}; order 6: \texttt{4299}, \texttt{20024}}{%
  \ifstrequal{#1}{prop8_masks}{$n=3$: \texttt{7}; $n=4$: \texttt{f}, \texttt{3a}; $n=5$: \texttt{2f}, \texttt{e6}, \texttt{11a}, \texttt{278}; $n=6$: \texttt{3dd}, \texttt{e92}, \texttt{ce8}, \texttt{1a4c}, \texttt{2154}, \texttt{45c0}}{%
  \textbf{[MISSING TABLE: #1]}}}}}}%
}